\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,microtype,xcolor}
\usepackage[width=151mm,height=231mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{ink}{HTML}{163C54}
\definecolor{sea}{HTML}{006864}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
 pdfauthor={Rui Hao},pdfsubject={Complex Geometry of Integers}}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]

\newtheorem{lem}[thm]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}

\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\eps}{\varepsilon}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\author{Rui Hao}
\date{}
\dedicatory{\upshape This is the sixty-fourth paper in the series \emph{Complex Geometry of Integers}.}

\hypersetup{pdftitle={CGI 64 — Accuracy Gains and Noise Thresholds for Reweighting Equispaced Quadrature}}
\newcommand{\RR}{\mathcal R}
\newcommand{\Tt}{\mathcal T}
\newcommand{\Uu}{\mathcal U}
\newcommand{\Ex}{\mathcal X}
\newcommand{\SE}{\text{\rm(SE)}}
\newcommand{\DE}{\text{\rm(DE)}}
\newcommand{\Aabs}{E^{\rm abs}_n}
\newcommand{\Aw}{E^w_n}
\title[CGI 64 --- Reweighting equispaced quadrature]{CGI 64 --- Accuracy Gains and Noise Thresholds\\ for Reweighting Equispaced Quadrature}
\subjclass[2020]{Primary 65D32, 41A55. Secondary 30H10, 41A46}
\keywords{Trapezoidal rule, equispaced samples, optimal recovery, conditioning,
weighted Hardy space, Blaschke product}
\begin{document}
\begin{abstract}
For integration on the real axis of a weighted bounded analytic
function on a strip, we determine sharp error equivalents for a
finite trapezoidal rule and for the best rule on an equispaced
grid. Both the mesh and the center are optimized. Reweighting
improves the error by a power of the sample size for exponential
tails, and by a larger factor for faster decay. We determine the
least exponential growth of the sum of absolute coefficients
compatible with asymptotic optimality. For single exponential
weights the corresponding absolute sample precision has a sharp
threshold at three halves of the balanced exponent. We give the
threshold for double exponential weights as a scalar maximum.
The threshold itself is attainable. The lower bound also applies
to deterministic algorithms with adaptive queries.
\end{abstract}
\maketitle

\section{Equispaced rules with free coefficients}

Three equally spaced readings illustrate the tradeoff between
integration error and sensitivity to noise. Write
\[
 \int_{-1}^{1} g(u)\dd u=\int_{\R}f(x)\dd x,\qquad
 u=\tanh x,\qquad f(x)=(1-u^2)g(u).
\]
Take \(x=-\tfrac12\log 3,0,\tfrac12\log 3\), so
\(u=-1/2,0,1/2\). Both rules below integrate \(g=1\) exactly.
For \(g(u)=u^2\) the three readings of \(f\) are
\(3/16,0,3/16\) and the integral is \(2/3\).
\[
\begin{array}{lccc}
\toprule
 \text{Coefficients on }f & \text{Estimate} & \text{Absolute error}
                         & \sum_i |v_i|\\
\midrule
 (4/5,4/5,4/5)       & 3/10 & 11/30 & 12/5\\
 (16/9,-2/3,16/9)    & 2/3  & 0     & 38/9\\
\bottomrule
\end{array}
\]
With absolute errors at most \(\delta\) in the readings of \(f\),
the largest change in the output is \(\delta\sum_i|v_i|\).
Errors with the signs of the coefficients attain this bound.
The second rule integrates the quadratic exactly and increases
this sensitivity by \(95/54-1\approx75.93\%\). This comparison
concerns two explicit rules on one grid.

For the optimal rules on growing grids, Theorem~\ref{t:noise}
gives a sharp precision threshold. For single exponential tails
and tolerance \(\exp(-\tau M)\), the optimal noisy error divided
by the optimal exact-data error on equispaced grids tends to one
at \(\tau=1.50\). At \(\tau=1.49\) its lower limit exceeds one.
Here \(M\) is the exponent in \eqref{e:sebal} for \(\sigma=1\).

Consider a weight with \(\omega(x)\sim c_\pm\ee^{-\beta|x|}\)
as \(x\to\pm\infty\) and a strip of half-width \(d\). Write
\(M_0=\sqrt{\pi d\beta n}\) and \(r=2d\beta/\pi\). Under the
analytic hypotheses below, the optimal error on an \(n\)-point
equispaced grid divided by the optimal error of an \(n\)-point
trapezoidal rule is asymptotic to
\begin{equation}\label{e:first}
             \sqrt{\Gamma(1+r)}
                     \left(\frac{\pi^2}{2M_0}\right)^{r/2}.
\end{equation}
Thus reweighting gains a factor of order \(n^{r/4}\). To attain
the optimal error including its leading constant, the sum of
absolute weights must grow at least as
\(\exp((1/2-o(1))M_0)\). We prove both assertions and identify
the absolute error per sample that preserves the gain.

\subsection{Information and weights}
Set \(S_d=\{z:|\operatorname{Im}z|<d\}\),
\(\lambda=\pi/(2d)\), \(J=2\pi d\).
We integrate \(f=\omega H\) on \(\R\), with \(H\) analytic on
\(S_d\) and \(\norm H_\infty\le1\). The weight \(\omega\) is
analytic and zero-free on \(S_d\), positive on \(\R\), and satisfies
\begin{align}
 \lim_{x\to\pm\infty}\int_{-d}^d|\omega(x+\ii y)|\dd y&=0,\notag\\
 G=\lim_{y\uparrow d}\int_\R
 \big(|\omega(x+\ii y)|+|\omega(x-\ii y)|\big)\dd x&<\infty .
 \label{e:traceass}
\end{align}
For the fixed-grid result assume also
\(\omega(x)=O(\ee^{-c|x|})\) on the real line for some \(c>0\).
For the optimized results use one of the following stronger hypotheses
as \(x\to+\infty\),
\begin{align}
 \omega(\pm x)\ee^{(\beta x)^\rho}&\longrightarrow c_\pm\in(0,\infty),
            &&\beta>0,\quad \rho\ge1,\tag{SE}\label{e:SE}\\
 -\log\omega(\pm x)&=\beta\ee^{\gamma x}+O(\log(2+x)),
            &&\beta>0,\quad 0<\gamma\le\lambda .
                       \tag{DE}\label{e:DE}
\end{align}
For example \(\exp(-z^2)\) satisfies \eqref{e:SE}.
At \(\gamma=\lambda\), the boundary modulus of
\(\exp(-2\beta\cosh(\lambda z))\) equals one, so its boundary
integral diverges. The weight
\begin{equation}\label{e:critical}
          \frac{\exp(-2\beta\cosh(\lambda z))}{1+z^2/b_0^2},
                   \qquad b_0>d ,
\end{equation}
satisfies both \eqref{e:traceass} and \eqref{e:DE}. Indeed, the
exponential has modulus at most one throughout the closed strip
and the rational factor is uniformly \(O((1+x^2)^{-1})\).
The logarithmic allowance in \eqref{e:DE} includes this endpoint.

The sites, step and associated exponent are
\begin{equation}\label{e:sites}
 y_i=a-S+(i-\tfrac12)h,\quad 1\le i\le n,\qquad
 h=2S/n,\qquad M_S=J/h=\pi dn/S .
\end{equation}
For \(\sigma=0\) write \(\RR_0(S,a)\) for the worst absolute
error of \(h\sum_i f(y_i)\). For \(\sigma=1\) let
\(\RR_1(S,a)\) be the least worst error of
\(\sum_i v_i f(y_i)\) over all real coefficients.
Set
\[
 \Tt_n=\inf_{S>0,\ a\in\R}\RR_0(S,a),\qquad
 \Uu_n=\inf_{S>0,\ a\in\R}\RR_1(S,a).
\]
Both errors concern the full complex unit ball. The results are
unchanged on its real-symmetric subclass.

For \(\Uu_n\) one can allow deterministic algorithms taking up
to \(n\) real readings and producing any output. The requirement
is that the sites on the path of all zero readings are contained
in some progression \eqref{e:sites}. In particular the grid may
be fixed in advance. For a fixed grid the norm of integration on
the subspace of functions vanishing at all sites is a lower bound
by testing both signs. A norm-preserving Hahn--Banach extension
of that restriction differs from integration by a functional of
the readings. This yields an optimal linear rule. Averaging with
the conjugate-reflected rule gives real coefficients. For an
adaptive algorithm complete its zero path to the full grid and
use the same lower bound. This proves the assertion, including
the possibility of early stopping.

\subsection{The fixed-grid error}
Let \(\Ex=(y_1+h\Z)\setminus\{y_1,\ldots,y_n\}\) be the set of
omitted sites. Use the notation
\[
 b_y(z)=\tanh(\lambda(z-y)/2),\qquad
 B(z)=\prod_{i=1}^n b_{y_i}(z)^\sigma,\qquad
 A_\sigma=h\sum_{x\in\Ex}\omega(x)|B(x)| ,
\]
interpreting \(B\equiv1\) when \(\sigma=0\). Put \(R=S-|a|\).

\begin{thm}\label{t:fixed}
Along any sequence of grids with \(h\to0,\ R\to\infty\) and,
for \(\sigma=1\), \(M_S\ee^{-\lambda R}=O(1)\), we have
\begin{equation}\label{e:split}
             \RR_\sigma(S,a)\sim G\ee^{-M_S}+A_\sigma .
\end{equation}
\end{thm}
The first term comes from the first Fourier harmonic of the
infinite lattice. Each omitted value contributes one power of the
modulus of the finite Blaschke product. The two terms add because
a single bounded analytic test can approach both bounds at once.

\subsection{Optimized errors}
All quantities in the next two theorems depend on \(\sigma\).
We suppress it except when comparing the answers. Write
\[
 K(s)=2\log\coth(\lambda s/2),\qquad
 F(s)=\frac{\sigma}{2J}\int_s^\infty K(v)\dd v\quad(s\ge0).
\]
Here \(K\) is used for \(s>0\) and \(F(0)=\sigma/4\).
Write \(\mathcal E_{n,0}=\Tt_n,\ \mathcal E_{n,1}=\Uu_n\).

\begin{thm}[Single exponential tails]\label{t:se}
Under \eqref{e:SE}, let \(T>0\) be the unique solution of
\begin{equation}\label{e:sebal}
 \min_{s\ge0}\{(\beta(T+s))^\rho+M F(s)\}=M,\qquad
 M=\pi dn/T,\qquad m=M/T .
\end{equation}
Let \(C_n=2\sqrt{c_+c_-}\,\ell\), where
\[
 \ell=\begin{cases}
  1/(\rho m), &\sigma=0,\\
  \sqrt{2\pi/(\lambda\rho m)}, &\sigma=1,\ \rho>1,\\
  \ee^r r^{-r}\Gamma(r)/\lambda,\quad r=\beta/\lambda,
                                     &\sigma=1,\ \rho=1 .
 \end{cases}
\]
Then
\begin{equation}\label{e:seopt}
 \mathcal E_{n,\sigma}\sim
  \ee^{-M}(1+1/\rho)G^{\rho/(\rho+1)}(\rho C_n)^{1/(\rho+1)} .
\end{equation}
A grid is asymptotically optimal exactly when
\[
 m(S-T)=\frac{\log(\rho C_n/G)}{\rho+1}+o(1),\qquad
 ma=\frac{\log(c_+/c_-)}{2\rho}+o(1).
\]
\end{thm}

\begin{thm}[Double exponential tails]\label{t:de}
Under \eqref{e:DE}, set
\[
 b=\beta\min_{s\ge0}\frac{\ee^{\gamma s}}{1-F(s)},\qquad
 q=1-F(s_*),\qquad p=1-\sigma/2 ,
\]
where \(s_*\) is the unique minimizer.
Let \(A=\pi d\gamma n\), \(M=A/W(A/b)\), \(T=\pi dn/M\), where
\(W(x)\ee^{W(x)}=x,\ W(x)>0\) for \(x>0\). Then
\begin{equation}\label{e:deopt}
             \mathcal E_{n,\sigma}\sim G\ee^{-M-p/q}.
\end{equation}
For \(\sigma=0\), \(b=\beta,\ q=p=1\). For \(\sigma=1\),
\(\beta<b<4\beta/3\) and \(3/4<q<1\).
\end{thm}

\subsection{Absolute precision and coefficient growth}
Use the grid restriction on the zero path also for noisy readings
\(f(y_i)+e_i\). Let \(\Aabs(\delta)\) denote the infimum of the
worst errors with \(|e_i|\le\delta\), and \(\Aw(\delta)\) the
corresponding quantity with \(|e_i|\le\delta\omega(y_i)\).
In the latter model the tolerance refers to the known weight.

\begin{thm}\label{t:noise}
Use \(\sigma=1\) and its \(M\) in Theorem~\ref{t:se} or
Theorem~\ref{t:de}. Define
\begin{equation}\label{e:k}
 \kappa=\begin{cases}
 \frac12,&\SE,\\[2pt]
 \displaystyle\max_{t\ge0}
  \left(\frac{\beta}{b}\ee^{-\gamma t}-\frac12-F(t)\right),
                                                      &\DE .
 \end{cases}
\end{equation}
In the DE case \(0<\kappa<1/2\).
\begin{enumerate}
 \item For any sequence of linear rules with exact-data error
 \((1+o(1))\Uu_n\), its coefficients on the readings of \(f\) satisfy
 \[
 \Lambda_n=\sum_{i=1}^n|v_i|,\qquad
 \liminf_{n\to\infty}\frac{\log\Lambda_n}{M}\ge\kappa .
 \]
 There are such rules for which the limit equals \(\kappa\).
 \item For fixed \(\tau>0\),
 \[
 \Aabs(\ee^{-\tau M})\sim\Uu_n\quad\Longleftrightarrow\quad
                         \tau\ge1+\kappa .
 \]
 Below the threshold the lower limit of the error ratio exceeds one.
 \item Uniformly for \(0\le\delta\le1\),
 \[
 \Aw(\delta)=\Uu_n+\delta\left(\int_\R\omega(x)\dd x+o(1)\right).
 \]
\end{enumerate}
\end{thm}

The precision threshold includes equality. In particular the
exponential rate of \(\Lambda_n\) alone would leave the endpoint
undecided. We give a sufficient rule by extrapolating the omitted
values and a converse by deleting a short block of zeros from a
test function. The theorem concerns deterministic sample accuracy.
It gives no cost bound for computing the coefficients themselves.

\subsection*{Prior results}
Sugihara \cite{Sug} obtained strip bounds for single and double
exponential formulas. Goda, Kazashi and Tanaka
\cite[Section 4.1 and Corollary 4.1]{GKT} matched the main
exponent for specified trapezoidal meshes up to polynomial factors.
Section~\ref{s:gains} gives equivalents for those meshes when the
corresponding tail constants exist. The infinite-lattice
calculation is the classical one reviewed in \cite{TW}.
Our lower bound has to realize its boundary contribution together
with two finite-grid tails.

For grids with freely chosen coefficients,
\cite[Proposition~7.1]{Free} gives the leading logarithmic
estimates under two-sided tail bounds. Here we determine
multiplicative equivalents under more precise tail conditions.
Section~\ref{s:gains} also compares the two grid rules with
unrestricted sampling on the disk diameter.

Dyn, Micchelli and Rivlin \cite{DMR} used Blaschke products in
recovery on a disk diameter, including sites equispaced in the disk
coordinate. Here the spacing is uniform in the strip coordinate.
Osipenko \cite[Theorems 5 and 6]{Os} considered inaccurate
information on a periodic strip and on an ellipse. Platte,
Trefethen and Kuijlaars \cite{PTK} obtained stability obstructions
for approximation from equispaced samples on a fixed interval.
We study one integral over the line with a grid whose length grows
with \(n\). Our threshold is relative to the sharp minimax error
for this grid restriction.

\section{The infinite lattice and a rule for the omitted samples}
\label{s:upper}

\subsection{Boundary values}
We first obtain \(L^1\) traces \(\Omega_\pm\) of \(\omega\) on
the two sides. Choose an analytic square root \(w=\sqrt\omega\).
The \(L^2\) norms of \(w_y(x)=w(x+\ii y)\) are bounded near both
boundaries by \eqref{e:traceass}. Fix one such \(y_0\).
With the convention
\(\widehat u(\xi)=\int_\R u(x)\ee^{-\ii x\xi}\dd x\), we have
\[
             \widehat w_y(\xi)=\ee^{-(y-y_0)\xi}\widehat w_{y_0}(\xi)
\]
for the horizontal lines in these neighborhoods, as \(L^2\)
transforms. To shift the contour first multiply \(w(z)\) by
\(\ee^{-\eta z^2}\), \(\eta>0\). Horizontal integrability follows
by Cauchy--Schwarz and the vertical sides vanish by
\eqref{e:traceass}. Let \(\eta\downarrow0\) using Plancherel on
each finite frequency interval. This proves the identity.
On each frequency half-line take \(y\) to the boundary where the
multiplier grows. Monotone convergence and the norm bound give
square integrability at that endpoint. The two endpoint transforms
now dominate the intermediate ones in modulus by their sum of
moduli. Thus \(w_y\) converges in \(L^2\) at either boundary.
Squaring gives the required traces. In particular
\(G=\norm{\Omega_-}_1+\norm{\Omega_+}_1>0\), and
\(\Omega_+=\overline{\Omega_-}\) by reflection.

\subsection{Separation of Fourier harmonics}
Write \(b'=y_1\) for the lattice origin. Exponential decay on the
line gives locally uniform convergence of
\(h\sum_{j\in\Z}f(b'+jh)\) as a function of \(b'\).
For \(l\ne0\) shift the Fourier integral toward the lower boundary
when \(l>0\) and the upper one when \(l<0\). This gives
\[
 |\widehat f(2\pi l/h)|\le\norm{\Omega_{-\operatorname{sgn} l}}_1
                           \ee^{-M_S|l|}.
\]
The absolutely convergent Fourier series of the periodization
therefore yields
\begin{align}
 D_h(f)&=\int_\R f-h\sum_{j\in\Z} f(b'+jh)
       =-\sum_{l\ne0}\ee^{2\pi\ii l b'/h}\widehat f(2\pi l/h),
       \label{e:alias}\\
 |D_h(f)|&\le G/(\ee^{M_S}-1).\notag
\end{align}
For real-symmetric \(H\) continuous up to the sides, the first two
harmonics together equal
\begin{equation}\label{e:harm}
 2\ee^{-M_S}\operatorname{Re}\left(
 -\ee^{2\pi\ii b'/h}\int_\R\Omega_-(x)H(x-\ii d)
                              \ee^{-2\pi\ii x/h}\dd x\right).
\end{equation}
The other terms cost \(O(\ee^{-2M_S})\) as \(h\to0\).

\subsection{Reweighting by extrapolation}
For \(\sigma=1\) and \(x\in\Ex\) set
\begin{equation}\label{e:ext}
 L_x(H)=B(x)\sum_{i=1}^n
   \frac{\lambda H(y_i)}{B'(y_i)\sinh(\lambda(x-y_i))}.
\end{equation}
We claim \(|H(x)-L_x(H)|\le |B(x)|\).
In disk coordinates \(t=\tanh(\lambda x/2),\ u_i=\tanh(\lambda y_i/2)\),
write \(H_0,B_0\) for the transformed functions.
If \(H_0\) extends across the circle, integrate
\[
 \frac{H_0(\zeta)}{B_0(\zeta)}
    \frac{1-t^2}{(\zeta-t)(1-t\zeta)}\,\frac{\dd\zeta}{2\pi\ii}
\]
over the unit circle. This is an average against Poisson measure
and has modulus at most one. The residues give
\[
 \frac{H_0(t)}{B_0(t)}
    -\sum_i\frac{(1-t^2)H_0(u_i)}
               {(t-u_i)(1-tu_i)B_0'(u_i)}.
\]
Multiply by \(B(x)\) and use
\(B'(y_i)=\lambda(1-u_i^2)B_0'(u_i)/2\) to get the claim.
Dilation \(H_0(\zeta)\mapsto H_0(r\zeta)\), \(r\uparrow1\),
removes the extension assumption.

Add \(h\sum_{x\in\Ex}\omega(x)L_x(H)\) to the finite trapezoidal
sum. This is a real linear combination of the original \(n\)
samples, since \(H(y_i)=f(y_i)/\omega(y_i)\) and the coefficient
series converge absolutely. With \(\sigma=0\) use the trapezoidal
sum itself. In both cases we obtain
\begin{equation}\label{e:upper}
                  \RR_\sigma(S,a)\le G/(\ee^{M_S}-1)+A_\sigma .
\end{equation}

\section{A common test for the central and exterior errors}\label{s:lower}

We prove a form of the lower bound that allows some factors to be
removed later. For \(\sigma=1\) let \(\widetilde B\) be \(B\)
or the product left after dropping factors whose sites are within
a fixed distance of either edge. For \(\sigma=0\) use
\(\widetilde B=1\).

\begin{lem}\label{l:test}
Under the hypotheses of Theorem~\ref{t:fixed} there are
real-symmetric \(H=\widetilde B Q\) with \(\norm Q_\infty\le1\)
such that, for \(f=\omega H\),
\begin{align}
 D_h(f)&\ge (G-o(1))\ee^{-M_S},\label{e:testcentral}\\
 h\sum_{x\in\Ex} f(x)&\ge
       (1-o(1))h\sum_{x\in\Ex}\omega(x)|\widetilde B(x)|.
       \label{e:testext}
\end{align}
\end{lem}
\begin{proof}
For \(\sigma=1\) the argument derivative on the lower boundary is
\[
 \frac{\dd}{\dd x}\arg \widetilde B(x-\ii d)=
    \sum_{i\ {\rm retained}}\frac{\lambda}{\cosh(\lambda(x-y_i))}.
\]
Extending this sum to the infinite lattice gives
\(\pi/h+O(1)\), since the integral of the summand as a function of
the site is \(\pi\) and its total variation bounds the Riemann-sum
error after division by \(h\). On \(|x|\le C_0\), the two tails
and any deleted factors cost
\(O_{C_0}(h^{-1}\ee^{-\lambda R})=O_{C_0}(1)\).
It follows that the phase functions
\[
 P_h(x)=-\ee^{2\pi\ii b'/h}\widetilde B(x-\ii d)
                       \ee^{-\ii\sigma\pi x/h}
\]
have modulus one and are equicontinuous on compact intervals.
For \(\sigma=0\) they are constant in \(x\).

Given \(\eps>0\), choose trigonometric polynomials \(p_h\)
with \(\sup_\R|p_h|\le1\) such that
\[
 \operatorname{Re}\int_\R \Omega_-(x) P_h(x)p_h(x)\dd x
                     \ge\norm{\Omega_-}_1-\eps .
\]
Their frequencies and coefficient sums in modulus may be bounded
in terms of \(\eps\) alone for the given sequence. Indeed, neglect
a tail of small \(L^1\) mass and take a finite uniform net of
the phases on the remaining interval. For each representative,
approximate the conjugate phase of its product with \(\Omega_-\)
in \(L^1(|\Omega_-|\dd x)\) by a continuous function of modulus
at most one. Projecting onto the closed unit disk preserves such
approximation. Extend periodically across a longer interval with
values in that disk, then take a Fejér mean. There are only
finitely many polynomials to choose from.

Set \(k=(2-\sigma)\pi/h\) and
\[
 V(z)=\ee^{\ii k(z+\ii d)}p_h(z+\ii d),\qquad
 Q_c(z)=V(z)+\overline{V(\bar z)} .
\]
On the lower side the first term has the required frequency
and the second has modulus \(O_\eps(\ee^{-2kd})\). On the upper
side their roles reverse. Thus the strip norm is at most
\(1+O_\eps(\ee^{-2kd})\) by the maximum principle, applied if
necessary after multiplication by \(\ee^{-\alpha z^2}\) and
then letting \(\alpha\downarrow0\). Divide by this bound. On
the real line \(Q_c=O_\eps(\ee^{-kd})\).

Choose \(Q_t=1\) if the number of retained factors is even and
\(Q_t=b_a\) otherwise. Then on the omitted lattice,
\(\widetilde B Q_t\ge0\) and \(|Q_t|=1-o(1)\) uniformly.
With \(\eta=1/R\) for sufficiently large \(R\), set
\[
 E(z)=\ee^{-\eta z^2},\qquad
 Q_0(z)=E(z)Q_c(z)+(1-E(z))Q_t(z).
\]
Comparing \(E(x+\ii y)\) with \(\ee^{-\eta x^2}\) gives
\[
 |E|+|1-E|\le 1+2(\ee^{\eta d^2}-1)
                     +d\ee^{\eta d^2}\sqrt{2\eta/\ee}=1+o(1).
\]
Divide \(Q_0\) by the displayed bound to get \(Q\).
On the omitted sites \(|E|\le\ee^{-R}\), so \eqref{e:testext}
holds. On the boundaries \(E\to1\) pointwise and is bounded.
Dominated convergence against \(|\Omega_-|\) and \eqref{e:harm}
now yield \(D_h(f)\ge(G-2\eps-o(1))\ee^{-M_S}\).
Taking \(\eps\) to zero sufficiently slowly proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:fixed}]
Use Lemma~\ref{l:test} with the full product. For \(\sigma=0\)
the two terms add to the error of the finite rule. For
\(\sigma=1\) all the retained observations vanish, so the same
sum is the integral. This proves the matching lower bound
to \eqref{e:upper}.
\end{proof}

\section{Locating the competitive grids}\label{s:loc}

The kernel is decreasing and convex, with
\[
 K'(s)=-\frac{2\lambda}{\sinh(\lambda s)},\qquad
 K(s)=4\sum_{\substack{j\ge1\\j\ {\rm odd}}}\frac{\ee^{-j\lambda s}}{j}.
\]
In particular \(\int_0^\infty K=J/2\) and
\(F(s+t)\le\ee^{-\lambda t}F(s)\) for \(s,t\ge0\).
Write the exterior potential on either side as
\[
 P_S(s)=-\log|B(a+S+s)|
       =\frac{\sigma}{2}\sum_{j=0}^{n-1}K(s+(j+1/2)h),\qquad s>0.
\]
Convexity and monotonicity yield
\begin{equation}\label{e:outside}
 M_S(F(s+h/2)-F(s+2S))
       \le P_S(s)\le M_S(F(s)-F(s+2S)).
\end{equation}
For the upper bound use the midpoint inequality. For the lower
one integrate from \(s+h/2\) onwards using left endpoints.
When \(M_S\ee^{-2\lambda S}=o(1)\) and \(h\to0\), we have
\begin{equation}\label{e:mid}
 P_S(s)=M_S F(s)+
 \begin{cases}
  o(1)&\text{uniformly for } s\ge s_0>0,\\
  O(1+|\log h|)&\text{uniformly for } s\ge h/2 .
 \end{cases}
\end{equation}
For the first estimate the composite midpoint error in the sum is
bounded by \(Ch\int_s^\infty K''=Ch|K'(s)|\), by integrating the
linear Taylor remainder over each cell. The second follows from
\eqref{e:outside} and the logarithmic singularity at zero.

We need two coarse bounds that apply even if all sites lie on one
side of zero. First, the test \(H=\prod_i b_{y_i}^2\) gives
\begin{equation}\label{e:coarse1}
 \RR_\sigma(S,a)\ge 2\min_{[-1,1]}\omega\,
                           \exp(-M_S-J/2).
\end{equation}
Indeed, extending the sum of \(K\) over the sites to the full
lattice gives a nonnegative periodic function with integral
\(J\) per period. Its integral over \([-1,1]\) is at most
\((2/h+1)J\). Apply Jensen's inequality.

Second, suppose \(R\le D\) with \(D\to\infty\), and after reflection
take \(a\le0\), so \(R=a+S\). For \(s>0\) we have
\[
             -\log|B(D+s)|\le M_D F(s),\qquad M_D=\pi dn/D .
\]
For \(S\ge D\) use \eqref{e:outside}. For \(1/\lambda\le S<D\)
use \(D-R\ge D-S\), the exponential bound on \(F\), and the
increase of \(\ee^{\lambda S}/S\) there. For \(S<1/\lambda\)
the left side is at most \(\sigma n K(D+s-1/\lambda)/2\),
which for \(\sigma=1\) is \(O(D\ee^{-\lambda D})M_D F(s)\)
by the series above. With \(H=B Q_t\) from the proof of
Lemma~\ref{l:test}, all exterior terms have the same sign and
\(|Q_t|=1-o(1)\) uniformly for \(x\ge D\). Thus for every
interval \(I\subset(0,\infty)\),
\begin{equation}\label{e:coarse2}
 \RR_\sigma(S,a)\ge
  (1-o(1))h\sum_{x\in\Ex\cap(D+I)}
      \omega(x)\ee^{-M_D F(x-D)}-\frac{G}{\ee^{M_S}-1}.
\end{equation}
Here the weight on the right is reflected as well if necessary.
No lower bound on \(R\) was used.

\section{Optimization for single exponential tails}\label{s:se}

Write \(V(x)=(\beta x)^\rho\) for \(x\ge0\).
For fixed \(n\), divide the minimum in \eqref{e:sebal} by \(M\).
It is a continuous strictly increasing function of \(T\).
Continuity follows by restricting the minimum locally to a compact
interval of \(s\), and strict increase follows from the positive
uniform increment of \(T V(T+s)\). The limit at zero is zero,
by first choosing \(s\) large, and the limit at infinity is
infinite. This proves uniqueness.

When \(\sigma=0\), \(s_*=0\) minimizes the expression and
\(T=(\pi dn/\beta^\rho)^{1/(\rho+1)}\).
For \(\sigma=1\), strict convexity and \(F'(0+)=-\infty\) give
a unique interior minimizer \(s_*\). Its two equations are
\begin{equation}\label{e:sestar}
 V(T+s_*)=M(1-F(s_*)),\qquad
 K(s_*)=\frac{2J\rho(1-F(s_*))}{T+s_*}.
\end{equation}
We have \(T\to\infty\), since otherwise testing a fixed large \(s\)
in the normalized minimum would contradict \eqref{e:sebal}.
As \(K(s)\sim4\ee^{-\lambda s}\) at infinity, the second equation
first gives \(s_*\to\infty\) and \(s_*=O(\log T)\), then
\begin{equation}\label{e:SEL}
 s_*=\lambda^{-1}\log(2T/(J\rho))+o(1),\qquad
 M F(s_*)\sim \rho m/\lambda,\qquad M\sim V(T).
\end{equation}
Here \(F(s)\sim K(s)/(2J\lambda)\). For either rule \(m\) tends
to \(\beta\) when \(\rho=1\), and tends to infinity otherwise.

\subsection{The two exterior sums}
Denote the right and left parts of \(A_\sigma\) by \(A_+\) and
\(A_-\). Uniformly for
\begin{equation}\label{e:windowse}
 S=T+u/m,\qquad a=v/m,\qquad
 |u|+|v|\le C(1+\log^+m),
\end{equation}
where \(\log^+m=\max(0,\log m)\), we claim
\begin{equation}\label{e:SEloc}
 M_S=M-u+o(1),\qquad
 A_\pm=(1+o(1))c_\pm\ell\,\ee^{-M-\rho(u\pm v)} .
\end{equation}
The first expansion has error \(O(u^2/M)\). For the tails the
exterior distances are \(s=(j+1/2)h,\ j\ge0\).
The two weights there are uniformly equivalent to
\(c_\pm\exp(-V(S\pm a+s))\).

For \(\sigma=0\) set \(s=y/m\). For bounded \(y\ge0\),
\[
 V(S\pm a+s)=M+\rho(u\pm v+y)+o(1).
\]
Convexity bounds the scaled integrand by a constant times
\(\ee^{-c y}\), and \(hm\to0\), giving \(\ell=1/(\rho m)\).

For \(\sigma=1\) start with \(W_T(s)=V(T+s)+M F(s)\).
If \(\rho>1\), then
\[
 W_T(s_*+y/\sqrt m)-M\longrightarrow\lambda\rho y^2/2.
\]
Indeed \(W_T''(s_*)/m\to\lambda\rho\) by \eqref{e:sestar},
and the third derivative on its unit neighborhood is \(O(m)\).
When \(\rho=1\), use the exponential tail of \(F\) to get
\[
 W_T(s_*+y)-M\longrightarrow
     \beta\left(y+\frac{\ee^{-\lambda y}-1}{\lambda}\right).
\]
These limits are uniform on bounded \(y\)-intervals. Replacing
\(W_T(s)\) by
\(V(S\pm a+s)+M_S F(s)\) increases it by
\(\rho(u\pm v)+o(1)\) in either local variable. In fact
\(V'(T+s_*)/m=\rho+O((\log T)/T)\), \(F(s_*)=O(1/T)\),
and the quadratic error of the shift is \(O((|u|+|v|)^2/M)\).

For clarity, the shifted continuous exponent has derivative
\(O((1+\log^+m)/T)\) at \(s_*\), and second derivative comparable
to \(m\) within unit distance of \(s_*\). Convexity then bounds
its increase from the value at \(s_*\) below by
\[
 c m\min\{|s-s_*|^2,|s-s_*|\}-o(1).
\]
On \(s\ge1\) the discrete potential differs from the continuous
one by \(o(1)\) by \eqref{e:mid}. On \(h/2\le s\le1\) we have
\(F(s)\ge F(1)>0\) and \(V(S\pm a+s)=(1+o(1))M\). The resulting
excess of order \(M\) absorbs the logarithmic error in
\eqref{e:mid}. Since \(h\sqrt m\to0\), the local Riemann sums
converge after rescaling. The Gaussian integral gives
\(\sqrt{2\pi/(\lambda\rho m)}\) for \(\rho>1\).
For \(\rho=1\), substitute \(v'=r\ee^{-\lambda y}\) in the
integral of the limiting exponential to obtain
\(\ee^r r^{-r}\Gamma(r)/\lambda\). This proves \eqref{e:SEloc}.

\subsection{Exclusion and minimization}
The centered grid with \(S=T\) gives \(O(\ee^{-M})\) by
\eqref{e:upper} and \eqref{e:SEloc}. Consider any grid with
error at most \(C_0\ee^{-M}\). Inequality \eqref{e:coarse1} gives
\(M_S\ge M-O(1)\), hence \(S\le T+O(1/m)\).
If \(R\le D=T-C(1+\log^+m)/m\), use \eqref{e:coarse2}
on \(s_*<s<s_*+1/m\). Throughout this interval
\[
 V(D+s)+M_D F(s)
 \le M-\rho C(1+\log^+m)+O(1)+o(1).
\]
The bounded term is independent of fixed \(C\). Indeed \(W_T\)
increases by \(O(1)\) on this interval and the translation expansion
in \eqref{e:SEloc} applies with \(u=-C(1+\log^+m)\).
The mesh satisfies \(hm=O(1/T)\). The lattice thus contributes
at least a constant times
\(\ee^{-M}\exp(\rho C(1+\log^+m))/m\), before subtraction of
\(O(\ee^{-M})\). For large fixed \(C\) this is impossible.
Consequently every competitive grid satisfies \eqref{e:windowse}
with a suitable constant, including those with unequal tail constants.

In this region \(M_S\ee^{-\lambda R}\to0\).
After division by \(\ee^{-M}\), Theorem~\ref{t:fixed} and
\eqref{e:SEloc} give the relative asymptotic expression
\[
       G\ee^u+\ell\ee^{-\rho u}
                     (c_+\ee^{-\rho v}+c_-\ee^{\rho v}).
\]
Minimizing first in \(v\) and then in \(u\) gives
\(v_*=\log(c_+/c_-)/(2\rho)\),
\(u_*=\log(\rho C_n/G)/(\rho+1)\).
Dividing by the minimum and writing \(U=u-u_*,\ V_0=v-v_*\)
leaves the function
\[
                 \frac{\rho\ee^U+\ee^{-\rho U}\cosh(\rho V_0)}{\rho+1}.
\]
It has compact sublevel sets and unique minimum one at zero.
This proves Theorem~\ref{t:se}. On any asymptotically optimal
grid each exterior sum accounts for a fraction tending to
\(1/(2(\rho+1))\) of the full error.

\section{Optimization for double exponential tails}\label{s:de}

The equation for \(T\) is \(b\ee^{\gamma T}=M=\pi dn/T\).
For \(\sigma=0\) the minimum defining \(b\) is at zero.
For \(\sigma=1\) the equation
\begin{equation}\label{e:deder}
      K(s_*)/(2J)=\gamma(1-F(s_*))
\end{equation}
has a unique positive solution since the left side decreases from
infinity to zero and the right side increases. It is the minimizing
condition. Comparison at zero gives \(\beta<b<4\beta/3\).
In both cases
\[
 D(s)=(\beta/b)\ee^{\gamma s}+F(s),\qquad
 D(s_*)=1,\qquad (\beta/b)\ee^{\gamma s_*}=q .
\]
For the reweighted rule,
\(D''(s_*)=\gamma^2q+\lambda/(J\sinh(\lambda s_*))>0\).
For the trapezoidal rule \(D'(0)=\gamma\).

\subsection{A logarithmically perturbed tail}
Let
\begin{equation}\label{e:dew}
 S=T+u\log M/M,\qquad a=v\log M/M,\qquad |u|+|v|\le C .
\end{equation}
Since \(\gamma T=\log(M/b)\), we have \(M_S=M-\gamma u+o(1)\).
Also \(M_S\ee^{-\lambda R}=O(1)\), including at
\(\gamma=\lambda\). We claim uniformly on this set that
\begin{equation}\label{e:DEloc}
 \log A_\pm=-M-\big(p+\gamma q(u\pm v)\big)\log M
                                      +O(1+\log\log M).
\end{equation}
For the model weight first consider
\(D_\pm(s)=\beta\ee^{\gamma(S\pm a+s)}+M_S F(s)\).
At \(s_*\) its value is
\(M+\gamma q(u\pm v)\log M+O(1)\).
For \(\sigma=1\) its derivative there is \(O(\log M)\), and
its curvature on a fixed small neighborhood is comparable to
\(M\). Thus integration on a window of width \(M^{-1/2}\)
gives a lower bound of this order times \(\exp(-D_\pm(s_*))\).
The full local upper bound has the same order by completing the
square. The mesh \(h\sim J/M\) gives identical bounds for the
sums multiplied by \(h\). On this neighborhood \eqref{e:mid}
applies with error \(o(1)\). Outside it, strict convexity gives a
gap \(cM\) followed on the right by at least linear growth of
slope \(cM\). Thus the \(O(\log M)\) error near zero is harmless.
For \(\sigma=0\) the first exterior midpoint adds \(O(1)\) to the
exponent at zero. Each further mesh step adds at least a fixed
positive constant, so the effective length is comparable to \(M^{-1}\).

For the actual weight the ratio to the model is between
\((2+S\pm a+s)^{-C_1}\) and \((2+S\pm a+s)^{C_1}\) on the two
sides for large \(n\). On each contributing window these factors
have logarithm \(O(1+\log\log M)\) since \(S\sim\gamma^{-1}\log M\).
For the remaining upper tail, bound the upper factor by
\(C(2+S)^{C_1}(1+s)^{C_1}\). The last power is absorbed by
the exponential or geometric bounds just obtained. This proves
\eqref{e:DEloc}.

\subsection{Exclusion and minimization}
Starting with \(u=v=0\) gives error \(O(\ee^{-M})\).
For any grid with such a bound we have \(S\le T+O(T/M)\)
by \eqref{e:coarse1}. If \(R\le D_0=T-C\log M/M\), use
\eqref{e:coarse2} with \(D_0\) and
\(s_*<s<s_*+3J/M\). The total lattice length in this interval,
counted as the number of points times \(h\), is at least \(J/M\)
for large \(n\), since \(h\le(1+o(1))J/M\). On the interval
\[
 \beta\ee^{\gamma(D_0+s)}+M_{D_0}F(s)
                    \le M-\gamma q C\log M+O_C(1).
\]
The allowed logarithmic perturbation contributes only
\(O(1+\log\log M)\). Choosing \(C>1/(\gamma q)\)
contradicts the assumed error. Hence \eqref{e:dew} covers
all competitive grids.

By \eqref{e:split} and \eqref{e:DEloc}, such grids must satisfy
\[
 u-|v|\ge-\frac{p}{\gamma q}
                  -O\left(\frac{1+\log\log M}{\log M}\right).
\]
The first term of \eqref{e:split} is therefore at least
\((1-o(1))G\ee^{-M-p/q}\).
For the matching bound use
\begin{equation}\label{e:dechoice}
             v=0,\qquad u=-\frac p{\gamma q}
                                      +\frac1{\sqrt{\log M}} .
\end{equation}
Both tails are \(o(\ee^{-M})\), including the logarithmic
perturbations, and the central term gives the asserted equivalent.
This proves Theorem~\ref{t:de}. It also shows that any
asymptotically optimal sequence satisfies
\(u\to-p/(\gamma q)\) and \(v\to0\).

\section{Prescribed meshes and the gain from reweighting}\label{s:gains}

\subsection{The meshes of Goda, Kazashi and Tanaka}
Take \(n=2j+1\) centered sites with the steps in
\cite[Section 4.1]{GKT}. For \(\sigma=0\) Theorem~\ref{t:fixed}
gives the equivalent
\begin{equation}\label{e:given}
 \RR_0\sim G\ee^{-J/h}+h\sum_{|l|>j}\omega(lh).
\end{equation}
In the SE case \(h=J^{1/(\rho+1)}(\beta j)^{-\rho/(\rho+1)}\),
so \((\beta jh)^\rho=J/h\). For \(\rho>1\), the tangent line
bound for the exponent gives a tail
\(O((jh)^{1-\rho}\ee^{-J/h})\). For \(\rho=1\) sum the geometric
progression. Thus under \eqref{e:SE}
\[
 \RR_0\sim
 \begin{cases}
 G\ee^{-J/h},&\rho>1,\\
 (G+(c_++c_-)/\beta)\ee^{-J/h},&\rho=1 .
 \end{cases}
\]
If only two-sided constant bounds on the SE weight are given, they
still give \(\RR_0\asymp\ee^{-J/h}\) at \(\rho=1\).
For the DE step \(h=\log(J\gamma j/\beta_2)/(\gamma j)\) with
\(\omega(\pm x)\lesssim\exp(-\beta_2\ee^{\gamma x})\),
\(\beta_2\ee^{\gamma jh}=J\gamma j\gg J/h\), with ratio tending
to infinity. Convexity gives a negligible tail and
\(\RR_0\sim G\ee^{-J/h}\). These are statements about the
specified trapezoidal rules.

\subsection{Both grids optimized}
Write subscripts 0 and 1 on \(T,M,m\) for the respective
solutions. Under \eqref{e:SE}, \(T_1\sim T_0\) and
\[
 1-F(s_*)=\frac{T_1}{T_0}
              \left(\frac{T_1+s_*}{T_0}\right)^\rho
\]
with the reweighted \(F,s_*\). By \eqref{e:SEL},
\(T_0 F(s_*)\to\rho/\lambda\). Taking logarithms first gives
\(T_0-T_1=O(\log T_0)\). A second expansion, with error
\(O(\log^2 T_0/T_0)\) after multiplication by \(T_0\), gives
\begin{equation}\label{e:gap}
 T_0-T_1=\frac{\rho}{\lambda(\rho+1)}
         \left(\log\frac{2T_0}{J\rho}+1\right)+o(1).
\end{equation}
Consequently \(M_1-M_0=m_0(T_0-T_1)+o(m_0)\).
For \(\rho>1\) the prefactors in \eqref{e:seopt} contribute only
\(O(\log T_0)\) to the logarithmic ratio, so
\[
 \log(\Tt_n/\Uu_n)\sim
      \frac{\rho}{\lambda(\rho+1)}\,m_0\log T_0 .
\]
For \(\rho=1\), \(m_0=\beta\). The ratio of the prefactors in
\(\Uu_n/\Tt_n\) tends to
\(\sqrt{\ee^r r^{-r}\Gamma(1+r)}\). Combining this with
\eqref{e:gap} and \(J\lambda=\pi^2\) proves \eqref{e:first}.

Under \eqref{e:DE}, differentiate \(M=A/W(A/b)\) with respect
to \(\log b\). The derivative is \(M/(1+W(A/b))\), uniformly
asymptotic to \(A/\log^2 n\) over the compact interval of
coefficients \([\beta,b_1]\). Therefore
\[
       \log(\Tt_n/\Uu_n)
            \sim \frac{\pi d\gamma n}{\log^2 n}\log(b_1/\beta).
\]
The fixed factor \(\ee^{-p/q}\) alone would miss this gain.

\subsection{The disk diameter}
For \(u=\tanh x\) take \(d=\pi/4\) and
\(\omega(x)=\operatorname{sech}^2x\). The unrestricted error
\(E_n^{\rm disk}\) and the grid error \(\Uu_n\) refer to the
same integral and to exact readings. Equal spacing is in \(x\).
The finite separation at \(n=400\) in
\cite[Proposition~7.2]{Free} compares these two errors. We can
now distinguish the contribution of reweighting from the cost
of restricting the sites. As \(n\to\infty\),
\[
 \frac{\Uu_n}{\Tt_n}\sim
       \sqrt{\frac{\pi}{\sqrt2}}\,n^{-1/4},\qquad
 \frac{\Uu_n}{E_n^{\rm disk}}\sim
 \frac{\exp\{\pi(1-1/\sqrt2)\sqrt n\}}{(2n)^{3/4}} .
\]
Indeed \(\beta=2,\ c_\pm=4,\ r=1,\ M_0=\pi\sqrt{n/2}\).
The identity
\(\abs{\omega(x\pm\ii\pi/4)}=2/\cosh(2x)\) gives \(G=2\pi\).
The boundary integrals converge by domination by this same
function, and the vertical side integrals vanish exponentially.
Thus \eqref{e:seopt} with \(\sigma=0\) yields
\(\Tt_n\sim4\sqrt{2\pi}\,\ee^{-M_0}\).
Equation~\eqref{e:first} gives the first ratio and hence
\(\Uu_n\sim4\pi\,2^{1/4}n^{-1/4}\ee^{-M_0}\).
Dividing by \(8\pi\sqrt n\,\exp(-\pi\sqrt n)\)
from \cite[Eq.~(1.1)]{Free} proves the second ratio.

\section{Coefficient growth and accuracy at the threshold}\label{s:suff}

We now set \(\sigma=1\), with \(T,M\) always taken for that rule.
In the DE case the value in \eqref{e:k} at zero is
\(\beta/b-3/4>0\), while every value is at most
\(\beta/b-1/2<1/2\). The unique maximizing point \(t_*>0\)
satisfies
\begin{equation}\label{e:tstar}
       \frac{K(t_*)}{2J}=\gamma(\beta/b)\ee^{-\gamma t_*}.
\end{equation}
Indeed \(\ee^{\gamma t}K(t)\) decreases strictly from infinity to
zero if \(\gamma<\lambda\) and to 4 if \(\gamma=\lambda\).
In the latter case \(2J\gamma\beta/b>3\pi^2/2>4\).
The derivative of the objective thus changes sign exactly once.

\subsection{Derivative of the finite product}
Write \(t_i=(i-1/2)h,\ t_i'=2S-t_i\). We have
\[
 \log\frac1{|B'(y_i)|}
 =\log(2/\lambda)
  +\tfrac12\left(\sum_{j=1}^{i-1}K(jh)+\sum_{j=1}^{n-i}K(jh)\right).
\]
For \(h\to0\), define \(D_i=M_S(1/2-F(t_i)-F(t_i'))\).
Uniformly in \(i\),
\begin{equation}\label{e:der}
 \frac1{|B'(y_i)|}\le Ch\ee^{D_i},\qquad
 \log\frac1{|B'(y_i)|}=D_i+O(\log(1/h)).
\end{equation}
Indeed the midpoint bound on the first sum integrates the kernel
from \(h/2\) to \(t_i\), and the other sum ends at \(t_i'\).
The total amount removed from \(D_i\) is
\(h^{-1}\int_0^{h/2}K=-\log h+O(1)\).
For the reverse logarithmic estimate integrate the decreasing
kernel from \(h\) to the corresponding endpoints, treating an
empty sum as zero.

Write \(w_i\) for the coefficients on \(f\) in the extrapolation
rule \eqref{e:ext} added to the finite trapezoidal sum.
For each \(x\in\Ex\) the distances to the sites are consecutive
positive multiples of \(h\). A harmonic sum up to distance one
and a geometric series beyond give
\[
       \sum_i\frac{h\lambda}{|\sinh(\lambda(x-y_i))|}
                                      \le C\log M_S .
\]
Thus, with \(H_*=\max_i\{-\log\omega(y_i)+D_i\}\),
\begin{equation}\label{e:norm}
       \sum_i|w_i-h|\le C A_1(\log M_S)\ee^{H_*}.
\end{equation}
The factor \(h\) from \eqref{e:der} matters in this bound.

\subsection{Optimizing to retain a logarithmic margin}
Take the grid in Theorem~\ref{t:se} with \(u=u_*,v=v_*\),
or use \eqref{e:dechoice} in Theorem~\ref{t:de}.
In each case the extrapolation rule is asymptotically optimal
by the matching bounds of Theorem~\ref{t:fixed},
\(A_1=O(\Uu_n)\) and \(M_S=M+O(\log M)\).

For \eqref{e:SE}, \(u_*\) is bounded above and \(v_*\) is fixed.
Since \(s_*=\lambda^{-1}\log T+O(1)\) and \(V'\asymp m\)
between \(S+|a|\) and \(T+s_*\), we get
\[
 \max_i(-\log\omega(y_i))\le V(S+|a|)+O(1)
                             \le M-c m\log T .
\]
This uses global comparability of \(\omega\) to \(\ee^{-V}\)
and \(V(T+s_*)\le M\). The correction \(M_S-M=O(1+\log^+m)\)
then gives \(H_*\le3M/2-c' m\log T\).

For \eqref{e:DE}, let \(t=\min(t_i,t_i')\). The grid is centered
and \(M_S=M+O(1)\). Uniformly, using positivity on compact sets,
\[
 -\log\omega(y_i)\le
   (\beta/b)\ee^{-\gamma t}(M+\gamma u\log M)+O(1+\log\log M).
\]
On a fixed bounded interval of \(t\), the term in \(u\)
contributes at most \(-c\log M\) for large \(n\). For all
sufficiently large \(t\) the objective in \eqref{e:k} is below
\(\kappa\) by a fixed amount. As \(F\ge0\), we conclude that
\(H_*\le(1+\kappa)M-c'\log M\).

In both cases \eqref{e:norm} and \(nh=2S=\ee^{o(M)}\) give
\begin{equation}\label{e:endpoint}
          \ee^{-(1+\kappa)M}\sum_i|w_i|=o(\Uu_n).
\end{equation}
Indeed \(\log\Uu_n=-M+O(\log M)\), and the margin in \(H_*\)
dominates \(\log\log M_S\). This proves the sufficient direction
in Theorem~\ref{t:noise}(2), including equality, and provides
the upper bound on the achievable coefficient exponent.

\section{A block of missing zeros}\label{s:necessary}

The converse must control rules using other coefficients as well
as algorithms that change their queries. Consider a sequence
of linear rules with noiseless error \((1+o(1))\Uu_n\), or the
completed zero paths of algorithms with noisy error at most
\((1+o(1))\Uu_n\). In either case
\(\Uu_n\le\RR_1(S,a)\le(1+o(1))\Uu_n\) by restriction to zero
data. Thus the location results apply and
\[
 S\sim T,\qquad M_S=M+O(\log M),\qquad
               G\ee^{-M_S}+A_1\sim\Uu_n .
\]

\subsection{Small values at the missing sites}
Fix \(0<\eps<\kappa/3\). Near the right edge measure distance
inwards by \(t=t_i'\). On any compact subinterval of \((0,\infty)\),
\[
 \frac{-\log\omega(y_i)}M+\frac12-F(t)
  =\begin{cases}
        3/2-F(t)+o(1),&\SE,\\
        (\beta/b)\ee^{-\gamma t}+1/2-F(t)+o(1),&\DE .
    \end{cases}
\]
The convergence is uniform by the locations in
\eqref{e:windowse} and \eqref{e:dew}. Choose a fixed short
interval \(I\subset(0,\infty)\) on which this quantity is at
least \(1+\kappa-\eps\). In SE take a sufficiently large fixed
distance, and in DE take distances near \(t_*\).

Let \(B_*\) be \(B\) with every factor for \(t_i'\in I\) deleted.
At a deleted site the product with just its own factor removed
has modulus \(2|B'(y_i)|/\lambda\). Removing the other factors
of the block reduces the negative logarithm by at most
\[
 \sum_{j=1}^{\lceil |I|/h\rceil}K(jh)
       \le C M_S|I|(1+|\log|I||)+O(\log M_S).
\]
There are at most two sites at each distance and each contributes
\(K/2\). The estimate follows by integration from zero.
By shrinking \(I\) once and using \eqref{e:der} and
\(F(2S-t)=o(1)\), we obtain for all large \(n\)
\begin{equation}\label{e:invisible}
                 |\omega(y_i) B_*(y_i)|
                         \le\ee^{-(1+\kappa-2\eps)M}.
\end{equation}
This holds at every site since the other sites remain zeros.
The number of deleted factors is \(|I|/h+O(1)\).

\subsection{A definite increase in the integral}
On the right exterior at distance \(s\) the logarithmic increase
in the product modulus is exactly
\[
 \log\frac{|B_*(a+S+s)|}{|B(a+S+s)|}
                    =\frac12\sum_{t_i'\in I} K(s+t_i').
\]
In the DE case it is at least \(c M\) for
\(|s-s_*|\le M^{-1/2}\). That window originally contributes
at least \(\ee^{-M}M^{-C}\) by the local lower bound in
Section~\ref{s:de}. The new exterior sum divided by \(\Uu_n\)
therefore diverges.

In the SE case take \(|s-s_*|\le1/\sqrt m\).
By \eqref{e:SEL} each kernel value is at least \(c/T\), and
the logarithmic increase is at least \(c' m\).
This window contributes a fixed positive fraction of the original
right tail by the local integrals in Section~\ref{s:se}, and that
tail contributes asymptotically \(1/(2(\rho+1))\) of \(\Uu_n\).
For \(\rho=1\) the growth factor need only exceed one by a fixed
amount. In all cases every other exterior modulus is nondecreasing.

Apply Lemma~\ref{l:test} with \(\widetilde B=B_*\). For the
resulting \(f=\omega B_*Q\), the remaining interior terms in
the infinite sum have total modulus after multiplication by
\(h\) at most
\[
              2S\ee^{-(1+\kappa-2\eps)M}=o(\Uu_n).
\]
The lemma preserves the central contribution, so for some
\(c_0>0\) independent of \(n\) this one function satisfies
\begin{equation}\label{e:contradiction}
       \int_\R f\ge(1+c_0)\Uu_n,\qquad
       \max_i|f(y_i)|\le\ee^{-(1+\kappa-2\eps)M}.
\end{equation}

If \(\tau<1+\kappa\), choose \(2\eps<1+\kappa-\tau\) as well.
Both \(f\) and \(-f\) can produce all zero readings. This
contradicts the assumed noisy error. If the lower limit of the
optimal noisy error ratio were one, an approximating sequence
along that subsequence would give the same contradiction.
For a linear rule on any subsequence with
\(\Lambda_n\le\ee^{(\kappa-3\eps)M}\), its output on this test
is \(o(\Uu_n)\), contradicting exact-data optimality to relative
error \(o(1)\). This proves the first two parts of
Theorem~\ref{t:noise} together with \eqref{e:endpoint}.

\section{Errors scaled by the known weight}\label{s:relative}

Put \(W_0=\int_\R\omega\). On a completed zero path choose a
unit-ball function \(H\) vanishing at the sites with
\(\int\omega H\) real and arbitrarily close to \(\RR_1(S,a)\).
Testing \(\pm\omega((1-\delta)H+\delta)\) gives
\begin{equation}\label{e:relLow}
                \Aw(\delta)\ge(1-\delta)\Uu_n+\delta W_0 .
\end{equation}

For the upper bound we must avoid an error independent of
\(\delta\), however small. Fix \(n\) and consider grids with
\(\RR_1(S,a)\le2\Uu_n\) approaching the infimum. Here
\(\Uu_n>0\), since the integral of the squared product for
arbitrary \(n\) real sites has a positive minimum after
compactification to the closed disk diameter. The integrand
is bounded by \(\omega\) and positive almost everywhere for
every limiting tuple. By grid localization and
Theorem~\ref{t:fixed}, uniformly for the chosen grids as \(n\)
grows,
\[
 M_S=M+O(\log M),\qquad A_1+\ee^{-M_S}=O(\Uu_n).
\]

For each grid take its exact optimal coefficients \(v_i\).
Test \(H_i=B/b_{y_i}\), which vanishes at every other site and
satisfies \(|H_i(y_i)|=2|B'(y_i)|/\lambda\).
On all exterior sites \(|H_i|\le C|B|/h\), since their distance
from \(y_i\) is at least \(h\). Comparing the optimal rule with
\eqref{e:alias} gives
\[
 |v_i-h|\omega(y_i)\frac{2|B'(y_i)|}{\lambda}
       \le 2\Uu_n+G/(\ee^{M_S}-1)+C A_1/h .
\]
By \eqref{e:der}, summation yields
\[
       \sum_i |v_i-h|\omega(y_i)\le
             C n\Uu_n\ee^{M_S/2}=o(1),
\]
since \(M/\log n\to\infty\). Also \(h\sum_i\omega(y_i)\to W_0\)
by the mesh limit and the real tail bound. Thus
\(\sum_i|v_i|\omega(y_i)=W_0+o(1)\) uniformly on these grids.
Let their exact errors decrease to the infimum at fixed \(n\).
This gives \(\Aw(\delta)\le\Uu_n+\delta(W_0+o(1))\).
Together with \eqref{e:relLow} it proves the final assertion of
Theorem~\ref{t:noise}, with a remainder uniform down to zero.

\section{Enclosures for the double exponential constants}\label{s:num}

For \(d=1\), the following decimal endpoints give rational
enclosures. The factor \(b/\beta\) sets the optimized mesh and
\(1+\kappa\) sets the absolute precision threshold.
\[
\begin{array}{c@{\quad}c@{\quad}c}
 \toprule
 \gamma& b/\beta&\kappa\\ \midrule
 1/2&(1.303628959406,1.303628959407)&(0.036748130220,0.036748130221)\\
 1&(1.330221336393,1.330221336394)&(0.003605706822,0.003605706823)\\
 \pi/2&(1.333114895691,1.333114895692)&(0.000246896162,0.000246896163)\\
 \bottomrule
\end{array}
\]
The last row is applicable, for example, to \eqref{e:critical}.

Here are details for checking the enclosures with rational
arithmetic. With \(y=\tanh(\lambda s/2)\) we have
\[
 s=2\operatorname{artanh}(y)/\lambda,\qquad K(s)=-2\log y,\qquad
 F(s)=\tfrac14+\frac2{\pi^2}
       \sum_{j\ge0}\frac{y^{2j+1}}{2j+1}
                     \left(\log y-\frac1{2j+1}\right).
\]
This follows by integrating \(\log y/(1-y^2)\) from zero.
The absolute tail of the sum after \(N\) terms is at most
\(y^{2N+1}(1-\log y)/(1-y^2)\).
Bracket the two roots of \eqref{e:deder} and \eqref{e:tstar}
in this coordinate, in that order, on \([10^{-5},1/4]\).
In the second equation retain the enclosure for \(b/\beta\)
from the first. Both signs at both final endpoints are strict.

The verification file \texttt{critical.py} uses 52 terms and
integer interval endpoints in units of \(10^{-44}\).
It encloses \(\pi\) by the alternating arctangent expansions in
Machin's identity, and evaluates \(\log y\) by binary scaling
and the series for \(\operatorname{artanh}\) at arguments at most
\(1/3\). Its remainder is bounded by the first omitted term divided by
one minus the squared argument. Exponentials at arguments of modulus at most one
use degree 52 with remainder at most \(3/53!\).
The file \texttt{critical.json} lists the rational root brackets.
The numerical enclosures illustrate the two different scalar
optimizations. The proofs of the general bounds do not use them.

\subsection*{Verification files}
The file \texttt{anc/README.txt} gives instructions for the eight
programs and their reference outputs. The script
\texttt{anc/opening.py} uses rational arithmetic to check the
three-point comparison on the first page. Its output appears in
\texttt{anc/opening.txt}. The threshold comparison follows from
Theorem~\ref{t:noise}.

\subsection*{Research direction, AI assistance and human review}
Rui Hao directed the research project and selected this result for the Complex Geometry of Integers series. He approved the opening three-point example, the comparison at the precision threshold and the inclusion of the verification programs and logs.

OpenAI's ChatGPT and Codex assisted with mathematical development, proof review, comparison with prior work, verification code and preparation of the manuscript. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
\noindent\emph{Rights notice.} HEX NOAI 1.0. No permission is granted
to use this manuscript for training or fine-tuning AI models without
the rights holder's express written consent.


\begin{thebibliography}{9}
\bibitem{DMR}
N. Dyn, C. A. Micchelli and T. J. Rivlin,
Blaschke products and optimal recovery in \(H^\infty\),
\emph{Calcolo} \textbf{24} (1987), 1--21.
\doi{10.1007/BF02576413}.

\bibitem{GKT}
T. Goda, Y. Kazashi and K. Tanaka,
How sharp are error bounds? Lower bounds on quadrature worst-case
errors for analytic functions,
\emph{SIAM J. Numer. Anal.} \textbf{62} (2024), 2370--2392.
\doi{10.1137/24M1634163}. Numbering follows \arxiv{2401.07196}.

\bibitem{Free}
R. Hao, Sharp quadrature errors and the cost of equally spaced
sampling for analytic functions, \emph{Complex Geometry of Integers}
61, \href{https://hexagonmath.org/abs/2701.00144v1}{Hexagon 2701.00144v1} (2027).

\bibitem{Os}
K. Yu. Osipenko, On \(n\)-widths, optimal quadrature formulas,
and optimal recovery of functions analytic in a strip,
\emph{Russian Acad. Sci. Izv. Math.} \textbf{45} (1995), 55--78.
\doi{10.1070/IM1995v045n01ABEH001635}.

\bibitem{PTK}
R. B. Platte, L. N. Trefethen and A. B. J. Kuijlaars,
Impossibility of fast stable approximation of analytic functions
from equispaced samples, \emph{SIAM Rev.} \textbf{53} (2011),
308--318. \doi{10.1137/090774707}.

\bibitem{Sug}
M. Sugihara, Optimality of the double exponential formula --
functional analysis approach, \emph{Numer. Math.} \textbf{75}
(1997), 379--395. \doi{10.1007/s002110050244}.

\bibitem{TW}
L. N. Trefethen and J. A. C. Weideman,
The exponentially convergent trapezoidal rule,
\emph{SIAM Rev.} \textbf{56} (2014), 385--458.
\doi{10.1137/130932132}.

\end{thebibliography}
\end{document}